\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Rn}{\mathbb R^n}
\newcommand{\BV}{\mathrm{BV}}
\newcommand{\B}{\mathcal B}
\newcommand{\E}{\mathcal E}
\newcommand{\A}{\mathcal A}
\newcommand{\G}{\mathcal G}
\newcommand{\HH}{\mathcal H}
\newcommand{\LL}{\mathcal L}
\newcommand{\ind}{\mathbf 1}
\newcommand{\rd}{\partial^{*}}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\ext}{\operatorname{ext}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\res}{\mathbin{\vrule height 1.4ex width .07ex depth 0pt
  \vrule height .07ex width .7ex depth 0pt}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\wstar}{weak$^*$}
\newcommand{\eps}{\varepsilon}
\title[Isometries and preduals of BV]{Linear isometries and isometric preduals
of functions of bounded variation}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{22 December 2026}

\begin{document}
\begin{abstract}
We give a formula for the $L^1$ norm of a real function of bounded
variation on $\Rn$ in terms of the full $\BV$ norm and the extreme
points of its unit ball. An isoperimetric argument then recovers the
dimension and shows that every surjective linear isometry is induced
by a rigid motion and a constant sign. We also recover the masses
of the absolutely continuous, jump and Cantor parts of the derivative.
Let $X$ be the canonical predual and let $m$ denote integration over
$\Rn$. We classify the isometric preduals contained in $X+\R m$.
They are parametrized by the closed $\BV$ unit ball, with isometry
classes given by the orbits of Euclidean motions. This yields a
continuum of pairwise nonisometric preduals, all isomorphic to $X$.
\end{abstract}
\maketitle

\section{Introduction}

For a positive integer $n$ let $E_n=\BV(\Rn)$ with norm
\begin{equation}\label{eq:norm}
 N(u)=\norm{u}_1+|Du|(\Rn).
\end{equation}
We use Euclidean length to define the variation of the distributional
derivative. Functions are real valued and are identified up to Lebesgue
null sets. The support of $u$ means $\{u\ne0\}$ modulo null sets.
All linear maps are real linear.

Which features of the two terms in \eqref{eq:norm} can be read from
their sum? Even disjointness presents a difficulty. For
$u=\ind_{(0,1)}$ and $v=\ind_{(1,2)}$ on the line one has
$uv=0$ almost everywhere, yet $N(u+v)=4<6=N(u)+N(v)$.
The jumps at $1$ cancel. We first give a way to remove the boundary
contribution using only the geometry of the unit ball.

Write $\B=\{u\in E_n:N(u)\le1\}$ and $\E=\ext\B$.
For a seminorm $p$ set
\begin{equation}\label{eq:overlap}
 H_p(u,v)=\lim_{t\to\infty}
 \left(p(u)+t p(v)-\frac{p(u+tv)+p(u-tv)}2\right).
\end{equation}
The expression in parentheses is nondecreasing for $t\ge0$ by the
triangle inequality and lies between $0$ and $p(u)$. The order of
the arguments matters. For $e,f\in\E$ define
\begin{equation}\label{eq:order}
 e^\perp=\{g\in\E:H_N(g,e)=0\},\qquad
 e\preceq f\quad\Longleftrightarrow\quad f^\perp\subseteq e^\perp .
\end{equation}

\begin{theorem}\label{thm:recover}
For every $u\in E_n$ one has
\begin{equation}\label{eq:L}
 L(u):=\sup_{e\in\E}\ \inf_{\substack{f\in\E\\e\preceq f}} H_N(u,f)
     =\norm{u}_1.
\end{equation}
Consequently $V(u):=N(u)-L(u)$ equals $|Du|(\Rn)$.
\end{theorem}

By the extreme point theorem of Bonicatto and Gusev
\cite[Proposition 3.1]{BG}, each $e\in\E$ is a signed normalized
indicator of an indecomposable set of finite perimeter. We show
that \eqref{eq:order} detects inclusion of these sets. Enlarging
a set to include a large ball moves its reduced boundary to a
region where $|Du|$ has arbitrarily small mass. This explains the
infimum in \eqref{eq:L}. Once $L$ and $V$ are known separately,
the sharp isoperimetric inequality identifies the balls, and their
intersection volumes give the distances between centers.

\begin{theorem}\label{thm:main}
Suppose that $T:E_n\to E_d$ is a surjective linear isometry.
Then $d=n$. There exist $Q\in O(n)$, $b\in\Rn$ and
$\eps\in\{-1,1\}$ such that, for every $u\in E_n$,
\begin{equation}\label{eq:rigid}
 (Tu)(y)=\eps u(Qy+b)\quad\text{for almost every }y\in\Rn.
\end{equation}
Conversely, each operator of this form is a surjective linear isometry.
\end{theorem}

The dimension assertion has a stronger isomorphic counterpart.
The preprint \emph{Dimension and the absolutely continuous gradient
in $\BV$} \cite{HamadBV} states that $E_n$ is isomorphic to a
complemented subspace of $E_d$ if and only if $n\le d$. Applied in
both directions this gives $n=d$ even for Banach space isomorphisms.
For $n\ge2$ that preprint also gives the bound $n\le d$ when
the inclusion $W^{1,1}(\Rn)\hookrightarrow E_n$ factors through
$E_d$. Its argument studies the span of the absolutely continuous
gradients of the images under the first map in such a factorization.
Our proof is independent of those assertions. It reads $n$ from
the exponent in \eqref{eq:profile} and determines the action of
the isometry on individual functions.

For comparison, Araujo \cite{Araujo} considers pointwise functions
on subsets of the real line with the sum of the supremum norm and
the classical variation. There the changes of variable are monotone
bijections. In the Sobolev setting of \cite{Hamad}, the norm sums
the $L^1$ norms of the individual derivatives, including the term
of order zero, and the linear parts of the changes of variable
are signed coordinate permutations. In \eqref{eq:norm} the entire
orthogonal group acts by isometries.

We turn to preduals. For a test function $\varphi$ put
$\ell_\varphi(u)=\int_{\Rn} u\varphi\,dx$ and set
\begin{equation}\label{eq:X}
 X=\overline{\{\ell_\varphi:\varphi\in C_c^\infty(\Rn)\}}^{\,E_n^*},
 \qquad m(u)=\int_{\Rn}u\,dx,\qquad Z=X+\R m .
\end{equation}
By a concrete isometric predual we mean a norm-closed subspace
$Y\subseteq E_n^*$ for which evaluation $J_Y:E_n\to Y^*$ is a
surjective isometry. Uniqueness up to isometry asks whether all
such preduals are linearly isometric. Strong uniqueness asks whether
they coincide as subspaces of $E_n^*$, cf.~\cite[Definition 2.5]{Kruse}.

\begin{theorem}\label{thm:pre}
The canonical predual $X$ is determined by the norm and linear
structure of $E_n$ through \eqref{eq:intrinsicX}. The concrete
isometric preduals of $E_n$ contained in $Z$ are precisely
\begin{equation}\label{eq:Y}
 Y_v=\{x+c m:x\in X,\ c\in\R,\ (1-m(v))c=x(v)\},
 \qquad v\in\B .
\end{equation}
The parameter $v$ is unique. All $Y_v$ are isomorphic to $X$, and
$Y_v$ and $Y_w$ are linearly isometric if and only if
$w=v\circ\phi^{-1}$ for some Euclidean motion $\phi$ of $\Rn$.
In particular $E_n$ admits a continuum of pairwise nonisometric
separable isometric preduals.
\end{theorem}

The parameter has a direct interpretation. If $N(u_k)$ stays
bounded, $u_k\to0$ in $L^1_{\loc}$ and $m(u_k)=1$, then $u_k$
converges to $v$ in $\sigma(E_n,Y_v)$. We show that convergence of
all such sequences characterizes the class in Theorem~\ref{thm:pre}.
An analogous question for $\ell_1$ led Casini, Miglierina and
Piasecki \cite{CMP} to hyperplanes of the space $c$ of convergent
sequences. They show that an $\ell_1$ predual for which the
standard basis is \wstar{} convergent is isometric to such a hyperplane.

Sections~\ref{sec:inclusion} and~\ref{sec:motions} prove
Theorems~\ref{thm:recover} and~\ref{thm:main}.
Section~\ref{sec:parts} gives separate formulas for the masses of
the three parts of $Du$. We recover $X$ in Section~\ref{sec:preduals}
and prove the classification in Section~\ref{sec:class}, where we
also exhibit a predual outside the class.

\section{Inclusion of sets and the two terms of the norm}
\label{sec:inclusion}

For a measurable set $A$ we write $|A|=\LL^n(A)$,
$P(A)=|D\ind_A|(\Rn)$ and denote the reduced boundary by $\rd A$.
All inclusions of measurable sets are understood modulo null sets.
A finite-perimeter set $A$ of positive finite measure is
\emph{indecomposable} if every partition $A=A_1\cup A_2$ into
disjoint finite-perimeter sets satisfying
$P(A)=P(A_1)+P(A_2)$ has a null member.

We use the following facts. Every set of finite measure and finite
perimeter admits a finite or countable partition into indecomposable
components with additive perimeters. Every indecomposable subset of
positive measure lies in one component
\cite[Theorem 1]{ACMM}, \cite[Theorem 2.10]{BG}.
In particular the union of two such indecomposable sets of positive
overlap is indecomposable. Balls are indecomposable, as follows also
from the sharp isoperimetric inequality. On the line the components
are intervals. Let $\mathcal I$ consist of the indecomposable sets of
positive finite measure and finite perimeter. By \cite[Proposition 3.1]{BG},
\begin{equation}\label{eq:ext}
 \E=\left\{\frac{\eps\ind_A}{|A|+P(A)}:
 \ \eps=\pm1,\ A\in\mathcal I\right\}.
\end{equation}
We use the structure and coarea theorems for $\BV$ in the form
given in \cite[Chapter 3]{AFP}. In particular
$|D\ind_A|=\HH^{n-1}\res\rd A$, and the essential boundary agrees
with $\rd A$ up to an $\HH^{n-1}$-null set.

We recall the short argument for \eqref{eq:ext} with the normalization
in \eqref{eq:norm}. A nonzero $u$ gives an extreme point $u/N(u)$ if
and only if every splitting $u=g+h$ with $N(u)=N(g)+N(h)$ has
$g,h$ nonnegative multiples of $u$. This follows by normalizing the
summands in the definition of extremality. By coarea the splittings
into positive and negative parts and, for $u\ge0$, into
$\min(u,t)$ and $(u-t)^+$, $t>0$, are norm additive. An extreme
point therefore has constant sign on its support and only one
nonzero value. Indeed two distinct positive values in the essential
range would give a nonproportional splitting at an intermediate
level. A perimeter-additive partition of its support must likewise
be trivial.

Conversely, let $A\in\mathcal I$ and write $\ind_A=g+h$ with
$N(\ind_A)=N(g)+N(h)$. Equality in the two triangle inequalities
gives $0\le g,h\le\ind_A$ and
$|Dg|+|Dh|=|D\ind_A|$ as measures. In particular $|Dg|$ vanishes
on the set of density-one points of $A$. The constancy criterion
for indecomposable sets \cite[Proposition 2.15]{BG} implies that
$g$ is constant almost everywhere on $A$, which proves the converse.

\begin{lemma}\label{lem:overlap}
Let $\mu,\nu$ be finite Euclidean vector measures on the same
measurable space, and let $p$ be the total variation norm. If
$\mu=f|\nu|+\mu_s$ with $\mu_s\perp|\nu|$, then
\[
 H_p(\mu,\nu)=\int |f|\,d|\nu|.
\]
Consequently, if $v=a\ind_A\in E_n$ and $a\ne0$, then
\begin{equation}\label{eq:local}
 H_N(u,v)=\int_A |u|\,dx+|Du|(\rd A).
\end{equation}
\end{lemma}

\begin{proof}
Write $\nu=\theta|\nu|$, where $|\theta|=1$ almost everywhere
with respect to $|\nu|$. The singular terms cancel. The integrand
that remains is
\[
 |f|+t-\tfrac12\bigl(|f+t\theta|+|f-t\theta|\bigr).
\]
It lies between $0$ and $|f|$ and converges to $|f|$ by
differentiability of Euclidean length at $\theta$. Dominated
convergence proves the first assertion. Apply it separately to
$u\,dx,v\,dx$ and $Du,Dv$. Since $|Du|\ll\HH^{n-1}$ and
$|Dv|=|a|\HH^{n-1}\res\rd A$, the part of $Du$ absolutely
continuous with respect to $|Dv|$ is precisely $Du\res\rd A$.
\end{proof}

Recall the preorder $\preceq$ from \eqref{eq:order}. It identifies
an extreme point and its negative.

\begin{lemma}\label{lem:order}
If $e,f\in\E$ have supports $A,B$, respectively, then
$e\preceq f$ if and only if $A\subset B$.
\end{lemma}

\begin{proof}
For $g\in\E$ with support $C$, formula \eqref{eq:local} gives
\begin{equation}\label{eq:perp}
 g\in f^\perp
 \quad\Longleftrightarrow\quad
 |B\cap C|=0\quad\text{and}\quad
 \HH^{n-1}(\rd B\cap\rd C)=0 .
\end{equation}
Suppose $A\subset B$ and $g\in f^\perp$. At every point of
$\rd A\cap\rd C$ both $A$ and $C$ have density $1/2$. Since
$A\subset B\subset C^c$, the density of $B$ there is $1/2$ as well.
Such points belong to $\rd B$ up to an $\HH^{n-1}$-null set.
Now \eqref{eq:perp} gives $g\in e^\perp$.

Conversely, suppose $|A\setminus B|>0$. There is an open set $U$
of finite perimeter containing $\rd B$ with
$|U|<|A\setminus B|$. Indeed, cover $\rd B$ by countably many
open balls of radii $r_i<\delta$ with
$\sum_i r_i^{n-1}\le C_n(P(B)+1)$, using the definition of
Hausdorff measure. The union has volume at most
$C'_n\delta(P(B)+1)$ and finite perimeter by subadditivity and lower
semicontinuity. For $n=1$ it suffices to cover finitely many points
by short intervals.

The finite-perimeter set $(A\setminus B)\setminus U$ has positive
measure. Take any indecomposable component $C$ of it and let $g$ be
its normalized indicator. As $C$ is null in the open set $U$, its
reduced boundary misses $U$. Thus $g\in f^\perp$ whereas
$g\notin e^\perp$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:recover}]
Take $e=\ind_{B_R}/N(\ind_{B_R})$ for $B_R=B(0,R)$. If $e\preceq f$, then
$H_N(u,f)\ge\int_{B_R}|u|\,dx$ by Lemmas~\ref{lem:overlap}
and~\ref{lem:order}. Letting $R$ tend to infinity gives the lower
bound.

For the other inequality fix $e$ with support $A$. For all sufficiently
large $R$ we have $|A\cap B_R|>0$, so $A\cup B_R$ is indecomposable.
Its normalized indicator $f_R$ satisfies $e\preceq f_R$ and
$\rd(A\cup B_R)\cap B_R=\varnothing$. Consequently
\[
 H_N(u,f_R)\le \norm{u}_1+|Du|(\Rn\setminus B_R).
\]
The last term tends to zero. This proves the upper bound for each $e$.
\end{proof}

\section{Indicators, balls and isometries}\label{sec:motions}

We next determine the height of an indicator using the norm. This
step also determines the dimension. Put
\[
 \A=\{t e:e\in\E,\ t>0\}.
\]
Thus every $v\in\A$ is of the form $a\ind_A$ with $a\ne0$
and $A$ indecomposable. Join $v,w\in\A$ by an edge if
\begin{equation}\label{eq:edge}
 H_L(v,w)=H_L(w,v)>0
 \quad\text{and}\quad L(v+w)=L(v)+L(w).
\end{equation}
Use finite chains of edges to define the equivalence classes.

\begin{lemma}\label{lem:height}
The classes in \eqref{eq:edge} are exactly
$\mathcal C_a=\{a\ind_A:A\in\mathcal I\}$ for fixed $a\in\R\setminus\{0\}$.
For a class $\mathcal C$ and $s>0$ put
\[
 I_{\mathcal C}(s)=\inf\{V(v):v\in\mathcal C,\ L(v)=s\}.
\]
If $\omega_n=|B(0,1)|$, then
\begin{equation}\label{eq:profile}
 I_{\mathcal C_a}(s)=n\omega_n^{1/n}|a|^{1/n}s^{1-1/n}.
\end{equation}
The minimizers are precisely $a\ind_B$ for balls $B$ of volume $s/|a|$.
\end{lemma}

\begin{proof}
For $v=a\ind_A$ and $w=b\ind_B$ one has
$H_L(v,w)=|a|\,|A\cap B|$. Hence \eqref{eq:edge} requires
$|A\cap B|>0$ and $a=b$. For the converse, a sufficiently large
ball meets both $A$ and $B$ in positive measure, giving a chain of
length at most two for equal coefficients. The constraint on $v$
fixes $|A|=s/|a|$. Apply the sharp Euclidean isoperimetric inequality
with its equality case \cite{FMP} to $V(v)=|a|P(A)$. For $n=1$ an
indecomposable set of finite positive length is an interval modulo
null sets and has perimeter two.
\end{proof}

The exponent in \eqref{eq:profile} determines $n$ since
$I_{\mathcal C}(2)/I_{\mathcal C}(1)=2^{1-1/n}$. Its value at $1$
then determines $|a|$. The two classes of height one are interchanged
by $u\mapsto-u$. No choice of a positive sign is inherent in the norm.

\begin{corollary}\label{cor:indicators}
A nonzero $u\in E_n$ is of the form $\pm\ind_A$ if and only if
it is a finite or $N$-convergent countable sum of members $v_i$ of
a single class of height one with $H_L(v_i,v_j)=0$ for $i\ne j$.
Here $A$ has finite measure and finite perimeter.
\end{corollary}
\begin{proof}
Decompose $A$ into indecomposable components. The sum of the norms
of their indicators is $|A|+P(A)$, so the resulting series converges
in $E_n$. Conversely, the condition on $H_L$ says the supports are
pairwise disjoint. The partial sums converge in $L^1$ to the signed
indicator of their union, which agrees with $u$ since $L\le N$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
An onto linear isometry preserves extreme points in both directions.
By \eqref{eq:L} it preserves $L$ and $V$ separately. It therefore
preserves the profiles in \eqref{eq:profile}. This proves $d=n$.
The whole class $\mathcal C_1$ is mapped onto $\mathcal C_\eps$
for one sign $\eps$. The minimizers in Lemma~\ref{lem:height} give
bijections $\phi_r:\Rn\to\Rn$, one for each $r>0$, such that
\begin{equation}\label{eq:center}
 T\ind_{B(x,r)}=\eps\ind_{B(\phi_r(x),r)}.
\end{equation}

Since $H_L$ is preserved, so are the intersection volumes of two
balls of radius $r$. For centers at distance $\rho\in[0,2r]$ this
volume equals
\[
 2\omega_{n-1}\int_{\rho/2}^{r}(r^2-s^2)^{(n-1)/2}\,ds ,
 \qquad \omega_0=1.
\]
It is strictly decreasing on this interval and vanishes for
$\rho\ge2r$. Thus $\phi_r$ preserves distances less than $2r$.
Subdivision of a segment into pieces of length less than $2r$
shows that $\phi_r$ is $1$-Lipschitz. Apply the same argument
to its inverse. Each $\phi_r$ is therefore a Euclidean motion.

For $0<r<R$ the inclusion $B(y,r)\subset B(x,R)$ is equivalent to
$|y-x|\le R-r$. By Lemma~\ref{lem:order} applied to the normalized
indicators, the image of the closed ball $\overline B(x,R-r)$ under
$\phi_r$ is $\overline B(\phi_R(x),R-r)$. Its center is also
$\phi_r(x)$. Hence all maps $\phi_r$ coincide with a single motion
$\phi$.

Finally the linear span of ball indicators is dense in $L^1(\Rn)$.
Indeed a function in $L^\infty$ annihilating the span has zero
averages on all balls and vanishes by Lebesgue differentiation.
By the $L^1$ isometry property, \eqref{eq:center} gives
$Tu=\eps u\circ\phi^{-1}$ for every $u\in E_n$. This is
\eqref{eq:rigid}. The converse follows by change of variables
in the integral and in the distributional derivative.
\end{proof}

\section{The three parts of the derivative}\label{sec:parts}

Write $Du=D^a u+D^j u+D^c u$ for the absolutely continuous,
jump and Cantor parts of the derivative. The three measures are
mutually singular. We distinguish scalar invariants of $u$ from
vector measures, whose description requires coordinates.

For $g\in\G$, the group of surjective linear isometries of $E_n$,
write $gu=\eps u\circ\phi^{-1}$, $\phi(x)=Rx+d$ and $R\in O(n)$.
Testing against smooth vector fields gives
\begin{equation}\label{eq:push}
 D^\alpha(gu)=\eps R\,\phi_\#D^\alpha u,\qquad
                 \alpha\in\{a,j,c\}.
\end{equation}
Indeed this identity holds first for the entire derivative.
Motions preserve Lebesgue measure, approximate one-sided limits
on the transformed half-spaces and $\HH^{n-1}$-null sets. This
gives the identities for the first two parts and then for the
remainder. In particular, if $D^a u=\nabla u\,dx$, then
\[
 \nabla(gu)(\phi(x))=\eps R\,\nabla u(x)
 \qquad\text{for almost every }x\in\Rn .
\]

Equip $\G$ with the topology of pointwise $L$ convergence on $E_n$.
In particular $g\to I$ means $L(gu-u)\to0$ for every $u\in E_n$.
This is the ordinary topology on the motion parameters and the
sign. In fact, testing on indicators of balls of radius one forces
the sign eventually to be positive and the image centers to converge
to the original centers. Testing the origin and a basis suffices.
The converse follows by approximation in $L^1$ by continuous
compactly supported functions.

Let $\mathcal S$ be the linear span of all the signed indicators
recognized in Corollary~\ref{cor:indicators}. Only finite sums
are used in this span.
\begin{theorem}\label{thm:parts}
For $u\in E_n$ the following identities determine the three
masses from the norm and the linear structure.
\begin{align}
 |D^a u|(\Rn)&=\liminf_{g\to I}H_V(u,gu),\label{eq:ac}\\
 |D^j u|(\Rn)&=\sup_{v\in\mathcal S}H_V(u,v),\label{eq:jump}\\
 |D^c u|(\Rn)&=V(u)-|D^a u|(\Rn)-|D^j u|(\Rn).\label{eq:cantor}
\end{align}
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:overlap}, $H_V(u,v)$ is the mass of the part
of $Du$ absolutely continuous with respect to $|Dv|$.
Write $D^a u=\nabla u\,dx$. The absolutely continuous part gives
\[
 H_V(u,gu)\ \ge\ \int_{\{|\nabla(gu)|>0\}}|\nabla u|\,dx
 \ \ge\ \norm{\nabla u}_1-\norm{\nabla u-\nabla(gu)}_1 .
\]
By \eqref{eq:push} and continuity of rigid motions on $L^1$ the
last norm tends to zero as $g\to I$.

For the reverse inequality choose a Lebesgue null Borel set $Z$
carrying $D^j u+D^c u$. For $\tau_h u(x)=u(x-h)$ one has
\[
 \int_{\Rn}|D(\tau_h u)|(Z)\,dh
 =\int_{\Rn}\int_{\Rn}\ind_Z(x+h)\,dh\,d|Du|(x)=0.
\]
For almost every $h$, the singular part of $Du$ is therefore
singular with respect to $|D(\tau_h u)|$. Taking such $h$ arbitrarily
close to zero proves \eqref{eq:ac}.

If $v\in\mathcal S$, then $|Dv|$ is carried by a finite union of
reduced boundaries of finite $\HH^{n-1}$ measure. Both $|D^a u|$
and $|D^c u|$ vanish on this union \cite[Chapter 3]{AFP}. Hence
$H_V(u,v)\le |D^j u|(\Rn)$.

To prove equality, choose a countable dense set
$\{t_k:k\ge1\}\subset\R\setminus\{0\}$ such that
\[
 A_k=\begin{cases}
 \{u>t_k\},& t_k>0,\\
 \{u<t_k\},& t_k<0
 \end{cases}
\]
has finite perimeter for each $k$. This is possible by coarea and
each $A_k$ has finite measure because $u\in L^1$. At a jump point
with distinct finite one-sided limits there is a $t_k$ strictly
between them. The corresponding set has density $1/2$ at that
point. By the essential boundary theorem and countability,
\[
 \HH^{n-1}\left(J_u\setminus\bigcup_{k=1}^\infty\rd A_k\right)=0,
\]
where $J_u$ is the approximate jump set. Put
$v_l=\sum_{k=1}^l 3^{-k}\ind_{A_k}$. On
$S_l=\bigcup_{k\le l}\rd A_k$ the measure $Dv_l$ has density
with respect to $\HH^{n-1}\res S_l$ equal to a sum of weighted
unit normals. At almost every point the first nonzero term has
length greater than the sum of all later lengths. Thus $|Dv_l|$
and $\HH^{n-1}\res S_l$ are mutually absolutely continuous. It
follows that
\[
 H_V(u,v_l)=|D^j u|(S_l)\ \longrightarrow\ |D^j u|(\Rn).
\]
This proves \eqref{eq:jump}. Mutual singularity gives
\eqref{eq:cantor}.
\end{proof}

In particular the norm detects membership in $W^{1,1}(\Rn)$ by
$|D^a u|(\Rn)=V(u)$ and membership in $\mathrm{SBV}(\Rn)$ by
$|D^c u|(\Rn)=0$. Formula \eqref{eq:push} describes the remaining
coordinate and sign choices for the measures themselves.

\section{The canonical predual and the recovery of coordinates}\label{sec:preduals}

For the dual space property of Euclidean $\BV$ see
\cite[Remark 3.12]{AFP} and \cite[Theorem 5.3(b)]{FJP}.
In the metric setting, Pasqualetto \cite[Corollary 4.3 and
Theorem 5.7]{Pasq} constructs isometric preduals for $\BV_p$,
$1<p<\infty$, on complete or Radon metric measure spaces of
finite measure, and obtains a predual up to isomorphism for $\BV$ on
bounded PI spaces. Here the underlying measure is infinite. We
first identify the precise predual in \eqref{eq:X} and then use the
possible loss of mass at infinity to describe other preduals.

\begin{lemma}\label{lem:precriterion}
Let $E$ be a Banach space and $Y\subset E^*$ a norm-closed subspace
separating the points of $E$. If the closed unit ball $B_E$ is
$\sigma(E,Y)$-compact, then $Y$ is an isometric predual of $E$.
\end{lemma}
\begin{proof}
The evaluation map $J_Y:E\to Y^*$ is injective and contractive.
Every element of $B_{Y^*}$ has a Hahn--Banach extension in $B_{E^{**}}$.
By Goldstine's theorem and restriction, $J_Y(B_E)$ is \wstar{} dense
in $B_{Y^*}$. It is also \wstar{} compact, hence equals $B_{Y^*}$.
Injectivity and equality of the balls prove the assertion.
\end{proof}

\begin{proposition}\label{prop:X}
The space $X$ in \eqref{eq:X} is a separable isometric predual of
$E_n$. On each $N$-bounded set $\sigma(E_n,X)$ agrees with the
$L^1_{\loc}$ topology. Moreover
\begin{equation}\label{eq:intrinsicX}
 X=\overline{\Span\{\lambda_e:e\in\E\}}^{\,E_n^*},
 \qquad
 \lambda_e(u)=\lim_{t\to\infty}
 \frac{L(te+u)-L(te-u)}{2}.
\end{equation}
\end{proposition}

\begin{proof}
The bound $\norm{\ell_\varphi}_{E_n^*}\le\norm{\varphi}_\infty$
and separability of $C_0(\Rn)$ imply separability of $X$. Test
functions separate points. The ball $\B$ is compact for the
$L^1_{\loc}$ topology by local $\BV$ compactness, a diagonal
argument and lower semicontinuity of the two terms in $N$
\cite[Chapter 3]{AFP}. In particular the local limit belongs to
$\B$, by exhaustion with balls. Every $x\in X$ is continuous on
$\B$ for this topology, since the approximation in \eqref{eq:X}
is uniform there. The identity from this compact space to
$(\B,\sigma(E_n,X))$ is a continuous bijection onto a Hausdorff
space and hence a homeomorphism. Lemma~\ref{lem:precriterion} now
applies. Scaling gives the assertion on bounded sets.

For $e=a\ind_A\in\E$, dominated convergence gives
$\lambda_e(u)=\sgn(a)\int_A u\,dx$. The Sobolev inequality
$\norm{u}_{n/(n-1)}\le C_n V(u)$, with exponent $\infty$ when
$n=1$, shows that $L^n(\Rn)\ni h\mapsto\ell_h\in E_n^*$ is
continuous. Approximation of $\ind_A$ in $L^n$ gives
$\lambda_e\in X$. Conversely, an element of $X^*=E_n$ annihilating
all $\lambda_e$ integrates to zero over every ball, hence vanishes.
Hahn--Banach gives \eqref{eq:intrinsicX}.
\end{proof}

Together with \eqref{eq:L}, formula \eqref{eq:intrinsicX} specifies
the full topology $\sigma(E_n,X)$ without choosing coordinates.
On bounded sets one can use the seminorms
$u\mapsto H_L(u,e)$, $e\in\E$, instead. Indeed they include the
integrals of $|u|$ over all balls. For an unbounded support $A$
of finite measure, the tail is bounded by
$C_n V(u)|A\setminus B_R|^{1/n}$, uniformly small on $\B$.

\begin{corollary}\label{cor:coordinates}
The norm determines a realization of all the functions on one
Euclidean space up to a common rigid motion and a global sign.
In this realization the three vector measures are determined up
to the transformation in \eqref{eq:push}.
\end{corollary}
\begin{proof}
Choose one of the two classes of height one. In that class the
minimizers in \eqref{eq:profile} with $s=\omega_n$ represent the
unit balls. Regard these minimizers as points of a metric space.
Whenever two of the balls have positive overlap, the integral in
the proof of Theorem~\ref{thm:main} determines their center distance
from $H_L$. For an arbitrary pair take the infimum of the sums of
these distances along finite chains of overlapping unit balls.
The triangle inequality and subdivision of a segment show that the
resulting metric is exactly the Euclidean metric of the centers.

Identify this space isometrically with $\Rn$. For $0<r<1$, a
minimizer with $s=\omega_n r^n$ represents a ball of radius $r$.
The unit balls containing it correspond to a closed ball of radius
$1-r$ in the recovered metric space. Its center locates the smaller
ball by Lemma~\ref{lem:order}. Let $e(x,r)$ be the resulting signed
indicator normalized by $N$. By \eqref{eq:intrinsicX} and Lebesgue
differentiation,
\[
 \lim_{r\downarrow0}\frac{\lambda_{e(x,r)}(u)}{\omega_n r^n}
    =\eps u(x)\qquad\text{for a.e. }x
\]
in the chosen coordinates, where the class fixes $\eps$ for all $u$.
The distributional derivative and its three parts can now be taken
in these coordinates. Changing the identification or the class acts
as in \eqref{eq:push}.
\end{proof}

\section{Classification in a one-dimensional extension}
\label{sec:class}

The space $Z=X+\R m$ is itself intrinsic. Choosing a class of
height one fixes $m$ up to sign. Indeed, the unique $L$-continuous
linear functional taking the value $L(f)$ on every member $f$ of
that class is $m$ or $-m$, since the span of the ball indicators
is dense for $L$. Either choice gives the same $Z$.

The functional $m$ records the signed integral that can be lost under
local convergence. For instance, if $f\in C_c^\infty(\Rn)$ has integral
one, the functions $f(\,\cdot-ke_1)$ tend to zero in $\sigma(E_n,X)$
but their integrals are all one. In particular $m\notin X$. We will
identify the norm on $Z^*$, classify the preduals contained in $Z$
and determine which of them are isometric.

\subsection*{The additional coordinate in the dual}
For use in the last example we allow a bounded real weight $g$.
Put $q(u)=\int_{\Rn}g u\,dx$ and suppose $\norm{g}_\infty\le1$.
Assume there is a sequence $(h_k)$ in $E_n$ such that
\begin{equation}\label{eq:disperse}
 h_k\longrightarrow0\ \text{in }L^1_{\loc},\qquad
 q(h_k)=1,\qquad N(h_k)\longrightarrow1.
\end{equation}
For $q=m$, take a nonnegative $\rho\in C_c^\infty(\Rn)$ of
integral one and set
\begin{equation}\label{eq:dilate}
 h_k(x)=k^{-n}\rho(x/k).
\end{equation}
Indeed, $N(h_k)=1+k^{-1}V(\rho)$ and the functions converge
uniformly to zero.

\begin{lemma}\label{lem:escape}
Suppose $u_k\in\B$, $u_k\to u$ in $L^1_{\loc}$ and $q(u_k)\to b$.
Then
\begin{equation}\label{eq:escape}
 N(u)+|b-q(u)|\le 1 .
\end{equation}
\end{lemma}
\begin{proof}
Proposition~\ref{prop:X} gives $u\in\B$. For $B_R=B(0,R)$ we have
\[
 1\ge \int_{B_R}|u_k|\,dx+|Du_k|(B_R)
             +\left|q(u_k)-\int_{B_R}g u_k\,dx\right|.
\]
For fixed $R$, take the lower limit in $k$, using lower
semicontinuity of the variation on $B_R$ and local $L^1$ convergence
in both integrals. Now let $R$ tend to infinity.
\end{proof}

\begin{proposition}\label{prop:dualZ}
Let $Z_q=X+\R q$ and let $\eta_q(x+cq)=c$. Under
\eqref{eq:disperse}, the map
\begin{equation}\label{eq:split}
 E_n\oplus_1\R\longrightarrow Z_q^*,\qquad
 (u,a)\longmapsto J_{Z_q}u+a\eta_q
\end{equation}
is a surjective linear isometry. Here $J_{Z_q}$ denotes evaluation.
\end{proposition}

\begin{proof}
Since $x(h_k)\to0$ for every $x\in X$, we have $q\notin X$,
and $Z_q=X\oplus\R q$ is norm closed. Moreover
\[
 |c|=\lim_k |(x+cq)(h_k)|\le\norm{x+cq}_{E_n^*}.
\]
Thus $\eta_q$ has norm one, as seen by testing on $q$.
Every functional on $Z_q$ restricts on $X$ to evaluation at a unique
$u\in E_n$. Subtracting $J_{Z_q}u$ leaves a multiple of $\eta_q$.
This proves bijectivity, and the triangle inequality gives
$\norm{J_{Z_q}u+a\eta_q}\le N(u)+|a|$.

Conversely, suppose $\norm{J_{Z_q}u+a\eta_q}\le1$. By Hahn--Banach
and Goldstine's theorem, $J_{Z_q}(\B)$ is \wstar{} dense in the
unit ball of $Z_q^*$. Since $Z_q$ is separable, we can take a
sequence $u_k\in\B$ whose evaluations tend to $J_{Z_q}u+a\eta_q$.
Restriction to $X$ gives $u\in\B$ and $u_k\to u$ in $L^1_{\loc}$
by Proposition~\ref{prop:X}. Testing on $q$ gives
$q(u_k)\to q(u)+a$. Lemma~\ref{lem:escape} yields $N(u)+|a|\le1$.
\end{proof}

\subsection*{The hyperplanes}
We use the coordinates in \eqref{eq:split}, in which the pairing is
\begin{equation}\label{eq:pairing}
 \langle (u,a),x+cq\rangle=x(u)+c\bigl(q(u)+a\bigr).
\end{equation}

\begin{proposition}\label{prop:hyper}
Under \eqref{eq:disperse}, the concrete isometric preduals of $E_n$
contained in $Z_q$ are exactly the spaces
\begin{equation}\label{eq:hyper}
 Y_v(q)=\{y\in Z_q:y(v)=\eta_q(y)\},\qquad v\in\B .
\end{equation}
Each occurs for a unique $v$. The map
\begin{equation}\label{eq:graph}
 X\longrightarrow Y_v(q),\qquad
 x\longmapsto x+\frac{x(v)}{1-q(v)}\,q
\end{equation}
is a Banach space isomorphism.
\end{proposition}
\begin{proof}
Suppose $Y\subseteq Z_q$ is an isometric predual. Compose the
restriction $Z_q^*\to Y^*$ with the inverse of $J_Y$ to obtain a
contraction $P:E_n\oplus_1\R\to E_n$. Since $P(u,0)=u$,
\[
 P(u,a)=u+av,\qquad v=P(0,1)\in\B .
\]
The annihilator of $Y$ in $Z_q^*$ is therefore
$\ker P=\R(-v,1)$. Since $Y$ is norm closed it is the kernel in
$Z_q$ of $(-v,1)$. By \eqref{eq:pairing} this is exactly
\eqref{eq:hyper}. The second coordinate of $(-v,1)$ fixes the
normalization, so $v$ is unique.

Conversely, fix $v\in\B$. The annihilator of $Y_v(q)$ is
$\R(-v,1)$. By Hahn--Banach, $Y_v(q)^*$ is the isometric quotient
of $E_n\oplus_1\R$ by this line. Every coset has a representative
$(u,0)$, which acts by evaluation at $u$. Its quotient norm is
\[
 \inf_{a\in\R}\bigl(N(u-av)+|a|\bigr)=N(u)
\]
by the triangle inequality and $N(v)\le1$. This proves the
isometric predual assertion, including the case $N(v)=1$.

Finally $|q(v)|\le\norm{v}_1<1$ for every $v\in\B$. Indeed equality
$\norm{v}_1=1$ would force $Dv=0$, whereas the only integrable
constant on $\Rn$ is zero. Solving $(x+cq)(v)=c$ gives
\eqref{eq:graph}. Its inverse is the bounded projection
$y\mapsto y-\eta_q(y)q$ restricted to $Y_v(q)$.
\end{proof}

For $q=m$ we write $Y_v=Y_v(m)$, as in \eqref{eq:Y}.
In particular $Y_0=X$. The description $Y_v=\{x+x(v)m:x\in X\}$
holds when $m(v)=0$. For unrestricted $w\in E_n$ the graph
$\{x+x(w)m:x\in X\}$ is an isometric predual precisely when
\begin{equation}\label{eq:graphcriterion}
 N(w)\le 1+m(w).
\end{equation}
Indeed, the graph formula and the fact that $X$ separates points
give $w=v/(1-m(v))$, hence $N(w)\le 1/(1-m(v))=1+m(w)$.
Conversely \eqref{eq:graphcriterion} implies
$1+m(w)>0$, and $v=w/(1+m(w))$ belongs to $\B$ and gives that graph.

\subsection*{Convergence and isometry classes}
For every bounded sequence in $E_n$ we have the implication
\begin{equation}\label{eq:limit}
 \left.
 \begin{aligned}
 u_k&\longrightarrow u\quad\text{in } L^1_{\loc},\\
 m(u_k)&\longrightarrow b
 \end{aligned}
 \right\}
 \quad\Longrightarrow\quad
 u_k\longrightarrow u+(b-m(u))v\quad\text{in }\sigma(E_n,Y_v).
\end{equation}
In fact, for $y=x+cm\in Y_v$ one has $y(v)=c$, whence
\[
 y(u_k)\longrightarrow x(u)+cb=y\bigl(u+(b-m(u))v\bigr).
\]
In particular a sequence as in \eqref{eq:disperse} for $m$ converges
to $v$. The following criterion makes precise the role of $Z$.

\begin{proposition}\label{prop:test}
Let $Y\subseteq E_n^*$ be any concrete isometric predual of $E_n$.
Then $Y\subseteq Z$ if and only if every $N$-bounded sequence
$(u_k)$ with $u_k\to0$ in $L^1_{\loc}$ and $m(u_k)=1$ converges in
$\sigma(E_n,Y)$.
\end{proposition}
\begin{proof}
The forward implication follows from Proposition~\ref{prop:hyper}
and \eqref{eq:limit}. For the converse, let $v$ be the
$\sigma(E_n,Y)$ limit of the sequence $(h_k)$ in \eqref{eq:dilate}.
Since $N(h_k)\to1$, we have $N(v)\le1$ by \wstar{} lower
semicontinuity. Interlacing with $(h_k)$ shows that every sequence
in the assertion has the same limit $v$.

Fix $y\in Y$ and let $(f_k)$ be any sequence in $\B$ tending
locally to zero in $L^1$. Then
$u_k=f_k+(1-m(f_k))h_k$ is bounded, tends locally to zero and
has integral one. Subtracting $(1-m(f_k))y(h_k)$ from $y(u_k)$
gives
\[
 \bigl(y-y(v)m\bigr)(f_k)\longrightarrow0 .
\]
Thus $\lambda=y-y(v)m$ is continuous at zero on $\B$ for
$\sigma(E_n,X)$, since the latter topology on $\B$ is metrizable.

To see that $\lambda\in X$, take $\delta>0$. By this continuity
there are $x_1,\ldots,x_k\in X$ such that the restriction of
$\lambda$ to $F=\bigcap_{i=1}^k\ker x_i$ has norm at most $\delta$.
Extend that restriction by Hahn--Banach to a functional $\mu$ of
norm at most $\delta$ on $E_n$. Then
$\lambda-\mu\in F^\perp=\Span\{x_1,\ldots,x_k\}\subseteq X$.
Since $\delta$ is arbitrary and $X$ is closed, $\lambda\in X$.
This proves $y\in Z$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pre}]
Proposition~\ref{prop:X} identifies $X$, and
Proposition~\ref{prop:hyper} applied to $q=m$ gives the list in
\eqref{eq:Y} and the isomorphisms with $X$.
For a Euclidean motion $\phi$ write $U_\phi u=u\circ\phi^{-1}$.
Then $U_\phi^*X=X$ and $U_\phi^*m=m$, so
\begin{equation}\label{eq:orbit}
 U_\phi^*Y_w=Y_{U_\phi^{-1}w}.
\end{equation}
Indeed, $U_\phi^*$ preserves the coefficient of $m$, and
$(U_\phi^*y)(U_\phi^{-1}w)=y(w)$. This proves sufficiency of the
orbit condition.

For necessity, suppose $S:Y_w\to Y_v$ is a surjective linear
isometry. Via the evaluation maps its adjoint gives a surjective
linear isometry $T=J_{Y_w}^{-1}S^*J_{Y_v}$ on $E_n$, continuous
from $\sigma(E_n,Y_v)$ to $\sigma(E_n,Y_w)$. By
Theorem~\ref{thm:main}, $T=\eps U_\phi$. Choose
$h_k$ as in \eqref{eq:dilate}. Then $h_k\to v$ in
$\sigma(E_n,Y_v)$, whereas $Th_k$ tends to zero locally in $L^1$
and has integral $\eps$. By \eqref{eq:limit} and uniqueness of
limits,
\[
 Tv=\eps w,\qquad\text{hence}\qquad w=U_\phi v .
\]
The sign disappears because it also acts on the integral.

Finally choose $v_0$ with $N(v_0)=1$. The functions $tv_0$ for
$0\le t\le1$ have distinct norms, so they lie in distinct orbits.
Thus the $Y_{tv_0}$ are pairwise nonisometric. They are separable
by \eqref{eq:graph}.
\end{proof}

\begin{corollary}\label{cor:translation}
Among the concrete isometric preduals in $Z$, the canonical
predual $X$ is the only one invariant under the adjoints of all
translations.
\end{corollary}
\begin{proof}
By \eqref{eq:orbit} and uniqueness of the parameter, invariance
of $Y_v$ forces $v$ to be invariant under all translations.
If $v$ were nonzero, infinitely many disjoint translates of a ball
on which $\int |v|>0$ would contradict $v\in L^1$. Thus $v=0$.
\end{proof}

\begin{remark}
The restriction to $Z$ is genuine. Take $g=\ind_{\{x_1>0\}}$ and
$q(u)=\int g u\,dx$. Choosing $\rho$ supported in $\{x_1>0\}$
in \eqref{eq:dilate} gives \eqref{eq:disperse}. Translating a
compactly supported function of integral one to infinity in the
two directions $\pm e_1$ gives limits $1$ and $0$ under $q$.
Every element of $Z$ has the same limit on these two sequences,
so $q\notin Z$.

Choose $0\ne v\in\B$ supported in $\{x_1<0\}$. By
Proposition~\ref{prop:hyper}, $Y_v(q)=\{x+x(v)q:x\in X\}$ is an
isometric predual. It is not contained in $Z$, since some $x\in X$
has $x(v)\ne0$. It is not even isometric to any $Y_w$ in $Z$.
Indeed a surjective linear isometry $S:Y_w\to Y_v(q)$ would induce
an isometry $T$ on $E_n$ as above with $T^*|_{Y_w}=S$. But
Theorem~\ref{thm:main} implies $T^*Z=Z$, a contradiction.
\end{remark}

The intrinsic formula \eqref{eq:intrinsicX} singles out a predual
preserved by every surjective linear isometry. The family
\eqref{eq:Y} shows that this property is compatible with failure
of uniqueness even up to linear isometry.

\section*{Acknowledgments}

GPT-Astra 6.3 generated the entire manuscript, including the mathematical
arguments, proofs and \LaTeX{} source. The author's role was limited to providing the
prompts. The author contributed no original mathematical work or text.

\end{document}